\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}

\newcommand{\conv}{\operatorname{conv}}
\newcommand{\vol}{\operatorname{vol}}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[Flat ends in space]{Boundary segments and flat ends of spatial convex hull volume maximizers}
\begin{abstract}
At a maximum of spatial convex hull volume with fixed
length, no straight part of a path or of an embedded
tree can lie on the hull boundary. For a maximizing
tree with bounded variation tangents, a straight initial
interval at a leaf must continue all the way to a junction.
Consequently if the connected-set maximum is attained
by a finite polygonal tree, one with the fewest segments
has four straight terminal arms and two junctions.
Its connecting arc has at least five segments. We also
obtain a quantitative restriction on the number of
tangent lines by projecting to a planar zonotope.
\end{abstract}
\maketitle

\section{Results}
As in \cite{K,Leaves,Strain}, maximize
$W=6\vol_3(\conv E)$ at length at most one, either over
rectifiable paths with traversal length or over compact
connected sets with Hausdorff length. Write $M$ for the
maximum in the chosen problem. Both are at least
$1/(3\sqrt3\pi)$ by the one-turn helix. A maximizer in
either class uses the full length by scaling. A tree
below means an embedded finite tree of rectifiable arcs.

\begin{theorem}\label{main}
In either problem no nonconstant straight subarc of a
maximizing path or maximizing tree lies on the boundary
of its convex hull. In the connected problem let a
maximizing tree have unit tangents of bounded variation
on its arcs. At each leaf either it has no positive
straight initial interval, or the whole arc to the first
junction is straight. In the latter case that junction
is interior to the hull.
\end{theorem}
Such a tree can be chosen with at most four leaves by
\cite{Leaves}. A path maximizing only among paths is
covered by the first assertion. The assertion on straight
ends uses the freedom to change attachments.

\begin{theorem}\label{finite}
If the connected problem admits a maximizing polygonal
tree, take one with the fewest segments. It has no two
parallel segments, even oppositely directed. It has two
trivalent junctions with angles $120^\circ$, joined by
a polygonal arc of at least five segments. The two
remaining arms at each junction are single segments.
The four leaves span a tetrahedron whose six edges are
edges of the hull.
\end{theorem}
This is a necessary condition. It does not establish
finite attainment or determine the sharp volume.

\section{Bending a segment}
Suppose the boundary of the three-dimensional hull $K$
contains a straight subarc from $(-a,0,0)$ to $(a,0,0)$
in suitable coordinates, with $a>0$. Project along it
to the last two coordinates. The origin is a boundary
point of the projection since any supporting plane at
the midpoint contains the segment. Take a boundary ray
of the closed tangent cone of this projection at zero,
using the closure of all nonnegative multiples of points
of the projection. Rotate about the segment so the ray
points along positive $y$ and $K$ lies in $z\ge0$.

There are points $(x_j,y_j,d_j)\in K$ with $y_j>0$,
$y_j\to0$, $0\le d_j=o(y_j)$. Indeed choose projected
directions tending to the ray and shrink toward zero
by convexity. Put $h_j=\max(d_j,y_j^2)$. Replace the
segment by the two legs through $(0,0,-h_j)$, keeping
the rest of the set or traversal. The new hull contains
the old hull and the tetrahedron formed by both ends,
the new point and $(x_j,y_j,d_j)$. The latter has six
times volume $2ay_jh_j$. Its homothetic copy centred
at the new point with ratio $h_j/(h_j+d_j)\ge1/2$
lies in $z\le0$. Thus the gain in $W$ is at least
$ay_jh_j/4$.

The length cost is at most
$2(\sqrt{a^2+h_j^2}-a)\le h_j^2/a$. For trees use
a subinterval free of junctions. Intersections of the
new legs with the rest only decrease the length bound.
Scaling would require
\[
            M+ay_jh_j/4\le M(1+h_j^2/a)^3 .
\]
This contradicts $h_j/y_j\to0$. The argument allows a
flat face, an edge, or a unique supporting plane along
the segment.

\section{Cut planes}
Let $E$ be a maximizing tree in the connected problem.
At an interior differentiability point $p$ of an arc
oriented with unit tangent $u$, write $E_-,E_+$ for
the two closed pieces, with $E_+$ forward. Then
\begin{equation}\label{cut}
 u\cdot(x-p)\le0\quad(x\in E_-),\qquad
 u\cdot(y-p)\ge0\quad(y\in E_+).
\end{equation}
Indeed \cite[Section 4]{Strain} proves
\[
 W(E_-\cup(E_++v))\ge M+3M\,u\cdot v
\]
by shortening across the cut and convexity along
translations. For $v=x-p$ or $p-y$ the translated
pieces meet, with total length at most one. This gives
\eqref{cut}. In particular distances to a fixed point
of the tree are nondecreasing along any arc moving
away from that point in tree order, by differentiating
squared distance almost everywhere. Along any simple
subarc its diameter is therefore its endpoint distance.

We need two local facts. First, at a two-sided point
with outward one-sided tangents, their angle is at least
$120^\circ$. Indeed for outgoing unit vectors $u,v$
with $|u+v|>1$, the two cut points at arclength $s$
from the point could be connected to it through the
additional junction $s\delta(u+v)/|u+v|$ in centred
coordinates. The derivative of the limiting cost
divided by $s$ at $\delta=0+$ is $1-|u+v|<0$.
The lost arcs are within $o(s)$ of their two chords
in the new hull, hence volume loss is $o(s)$ by dilation
about an interior ball. This contradicts scaling.
The same argument at a junction gives precisely three
rays summing to zero by squaring their sum, as in
\cite{Leaves}.

Second, any relatively open interval of an arc free
of extreme points of the hull is straight. Replacing a
closed subinterval inside it by its chord preserves all
extreme points and hence the hull, so it cannot shorten
length. A leaf with a straight initial interval is extreme as well. To see this last
assertion, if a leaf $p$ is not extreme, it lies in
the convex hull of finitely many extreme points different
from it. This alone does not permit trimming a curved
end. For our application the end is straight. Its open
interior contains no extreme points, and if the leaf is
not extreme, trimming a short piece then preserves the
hull, a contradiction.

\section{The first possible bend}
Start at a leaf $p$ with a straight initial segment.
Suppose its maximal such segment ends at $q$ before
a junction. The case of a single straight segment ending
at another leaf is impossible by positive volume.
There are hull extreme points at $q$ or arbitrarily
close on the forward arc. Otherwise a small interval
about $q$ is straight by the preceding argument.
Here extreme points of the convex hull of a compact
set belong to the set itself.

Choose a smooth cut at arclength $s_j\downarrow0$
beyond $q$, meaning a differentiability point with
unit tangent $u_j$. We can arrange an extreme point
$z_j$ between $q$ inclusive and this cut exclusive.
Indeed first pick such an extreme point tending to $q$
and then take the cut a little farther along. The forward
tangents tend essentially to their right limit $v$ by
bounded variation. We choose cuts with $u_j\to v$.
On the whole sufficiently short forward interval
$u_j$ has positive scalar product with almost every
tangent, uniformly bounded away from zero. Also
$u_j\cdot(q-p)>0$ for large $j$ since the outgoing angle
at $q$ is at least $120^\circ$. Thus $p,z_j$ both lie
strictly below the cut level in the $u_j$ coordinate.
All points strictly below it lie in the prefix by
\eqref{cut}.

Take the hull of a finite net of the tree of mesh
tending to zero, including $p,q,z_j$. The points
$p,z_j$ are vertices since they were extreme in the
whole hull. The vertices strictly below the cut level
induce a connected graph. Indeed a small generic tilt
with a slightly lowered level preserves this finite set,
and each vertex other than the lowest has a descending
edge by the tangent cone description of a polytope.
In the prefix the only possible vertices besides $p$
are within arclength $s_j$ of $q$, since $p,q$ were
included. Consequently $p$ has a hull edge to a point
tending to $q$. Taking a subsequence of supporting unit
normals gives a supporting plane of the full hull through
$p,q$ by convergence of the nets. This contradicts the
bending argument.

The first straight segment must therefore go to a junction.
If that junction were on the hull boundary, any supporting
normal there would have nonpositive scalar products
with all three outgoing rays. Since they sum to zero
all products vanish. The straight arm would again be
on the hull boundary. This proves Theorem~\ref{main}.

\section{A finite direction bound}
We show that a maximizing polygonal tree or a maximizing
polygonal traversal for its own unrestricted problem
would have at least nine unoriented tangent directions.
Suppose there are at most eight and choose a line of
largest length mass $\alpha\ge1/8$ with unit vector $z$.
Let $S$ be total projected length on $z^\perp$. Isotropy
and the directional estimate of \cite{Strain} give
\[
  S^2\le (1-\alpha)2/3,\qquad
  3M\le\sum_{i<j}|\det(z,v_i,v_j)|,
\]
where $v_i$ are the original edge vectors. The sum is
the area of the Minkowski sum of the projected segments.
Indeed adding one segment increases area by its length
times the old transverse width, and widths add.
This polygon has perimeter $2S$ and at most fourteen
sides, since each projected line contributes just two
opposite sides with lengths the sum on that line.
The planar polygonal isoperimetric bound gives
\[
             3M\le S^2/(14\tan(\pi/14)).
\]

For completeness the maximum area at fixed perimeter
among convex polygons with at most $N$ sides is attained
by compactness after anchoring. A maximizer uses all
$N$ sides, since otherwise replacing one edge by a
shallow outward bend gains first order area for second
order perimeter cost before rescaling. At a strictly
convex optimum varying one vertex on the ellipse with
fixed sum of distances to its two neighbours forces
equal incident lengths, by maximizing the altitude.
Thus all sides are equal. For $N\ge4$ any four consecutive
vertices form a cyclic quadrilateral. Indeed vary the
middle two with the end vertices fixed and all three
lengths preserved. With intervening diagonal $d$ splitting
the quadrilateral into two triangles, their area derivatives
in $d$ are $(d/2)\cot A,(d/2)\cot B$, where $A,B$ are
the opposite angles facing the diagonal, by the cosine
law. Hence $A+B=\pi$. Consecutive circles share three
vertices, proving cyclicity and thus regularity. Its area
is the squared perimeter divided by $4N\tan(\pi/N)$.

With $x=\pi/14$ this implies
\[
    \frac{\sqrt3}2\,(1+9/588)
    \le\frac{9\pi M}{2}\frac{\tan x}{x}
    \le 1-\alpha\le 7/8,
\]
impossible by squaring. Here $\tan x\ge x+x^3/3$
follows by integrating $1+\tan^2 x\ge1+x^2$.

\section{The polygonal case}
Choose a maximizing polygonal tree with the smallest
number of segments if one exists. Two parallel segments
would allow transfer of length from one to the other
in either direction up to contraction of one. All vertices
move parallel to one line. The hull volume is convex
in the transfer parameter by the fibre argument of
\cite{Strain} and bounded above by its value at zero.
Hence it is constant up to an endpoint. After contraction
the remaining positive segments still have total length
one, and form a maximizing tree. For precision, no
overlap of positive length is possible by scaling.
If distinct points of the contracted abstract tree had
the same image, delete a short open straight subinterval
on the path between them. The image stays connected
and its hull is unchanged by the chord, contradicting
scaling. This proves minimality excludes parallel pairs.

The finite tree also maximizes among trees up to its
vertex count. By Theorem 1 of \cite{Strain}, cutting
any two leaf edges gives a boundary triangle containing
both leaves, for every triangulation of the boundary.
They therefore form a clique in a planar graph and
there are at most four leaves. In fact their pairwise
segments are polytope edges since one may avoid any
given diagonal in triangulating a polygonal facet.
Four such vertices cannot be coplanar, since the
diagonals of a convex quadrilateral would intersect.

By Theorem~\ref{main} each terminal arm runs straight
to a junction. Two leaves alone are impossible and
three give just one balanced junction with three straight
coplanar arms. Thus there are four leaves and two
junctions by the tree degree sum. At least nine directions
are necessary, so after the four terminal segments at
least five remain on the connecting arc. This proves
Theorem~\ref{finite}.

The file \texttt{Item20Ends.lean} verifies the scalar
bending, scaling, reattachment, degree and numerical
inequalities. The geometric arguments, including the
limiting cut and the planar polygon bound, are written
proofs.

\end{document}